\documentclass[multixcb]{amstext-l}
\usepackage{url}
\usepackage{mathrsfs}
\usepackage{hyperref}
\usepackage{amsmath}
\usepackage{mathtools}

\DeclareMathAlphabet{\mathzc}{OT1}{pzc}{m}{it}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[chapter]

\theoremstyle{definition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{chapter}

\def\<#1>{$\langle$\textit{#1}$\rangle$}

\begin{document}

\frontmatter

\makeatletter
\def\currversion{\csname ver@amstext-l.cls\endcsname}
\makeatother

\title{Binary Regression for BV Class Conditional Probability}
\author{Rajesh Dachiraju\\Hyderabad, India\\rajesh.dachiraju@gmail.com\\[12pt]
        \smaller \currversion}

\maketitle
\begin{abstract}In this article we solve the problem of binary regression when the class conditional probability is a multivariate function of bounded variation. 
\end{abstract}
\tableofcontents

\mainmatter
\chapter{Introduction}
Binary Regression is a statistical method that estimates a relationship between a set of independent random variables and a dependent binary random variable. The dependency is defined as class conditional probability function. The k-nearest neighbour method solves the problem when the class conditional probability function belongs to the class of Lipschitz functions\cite{book} and kernel based methods solve the problem when the class conditional probability belongs to the kernel space\cite{10.5555/559923}.In this article we give a solution when the class conditional probability belongs to a wider class of BV functions(in the Vitali sense).
In chapter 2 we define a convex functional, in chapter 3 we define a convex random functional and in chapter 3 we give solution for binary regression problem.
\chapter{Convex functional}
\label{mnmz}
\subsection{Definitions}

Let $H^k(\Omega)$ denote the Sobolev Hilbert space of the functions defined on the set $\Omega$, $\mathbb{T}^m$ denote the $m $ - dimensional Torus. Defining a function on a torus $\mathbb{T}^m$ means the function is defined over $(0,1)^m$ and it is periodic with a period $T = (1,1\ldots 1) \in \{1\}^m$. Let $\mathbb{Z}^m$ denote the set containing all the $m$-tuples of integers.
\begin{definition}
	\label{kgradient}
	We define the $k$-gradient as 
\begin{equation}
\begin{aligned}
\nabla^kf = (\frac{\partial^{k}f}{\partial x_1^{k}},\frac{\partial^{k}f}{\partial x_2^{k}},...\frac{\partial^{k}f}{\partial x_m^{k}}   ). 
\end{aligned}
\end{equation}
\end{definition}
We define the functional $C_{\lambda}$ as 
\begin{equation}
\begin{aligned}
\label{eq7}
C_{\lambda}(f) = \frac{\lambda^2}{n}\sum\limits_{i=1}^{n}(f(\boldsymbol{p}_i)-q_i)^2 + \lambda\|\nabla^kf\|_{L^2(\mathbb{T}^m)}^2 + \|f\|_{L^2(\mathbb{T}^m)}^2, 
\end{aligned}
\end{equation}
where $k,m \in \mathbb{N}, k>\frac{m}{2}, 
\lambda \in \mathbb{R}^+ \mbox{ and } f \in TP_{\omega}$. 

The minimization problem is minimizing the functional defined in Equation \ref{eq7} over the space $ TP_{\omega}$ .

It can be shown that the functional in Equation \ref{eq7} is convex and has a unique minimizer in the space $C^0(\mathbb{T}^m)\cap H^k(\mathbb{T}^m) $, the proof of which is given in Appendix A of \cite{dachiraju2022approximationmultivariatefunctionbounded}. The space $TP_{\boldsymbol{\omega}}$ is a linear subspace of $C^0(\mathbb{T}^m)\cap H^k(\mathbb{T}^m) $ and hence it follows that the functional has a unique minimizer in the space $TP_{\omega}$, the space of trigonometric
polynomials of degree less than or equal to $\boldsymbol{\omega}$. 

\chapter{Convex Random functional}
A random functional could be 
\begin{itemize}
	\item an ensemble of maps acting from a function space to reals. 
	\item a map acting from a space of random processes to reals. 
	\item an ensemble of maps acting from a space of random processes to reals.
\end{itemize}
\theoremstyle{definition} For a convex random functional, over a given space of functions, the convexity is defined on its expected value. The expected value of the functional should satisfy the Jensen's inequality. The minimizer is unique, and the minimizer minimizes the expected value (follows from definition). Here the minimizer is a random process.

Define $\boldsymbol{q}_i$ to be binary random variables such that $P(\boldsymbol{q}_i=1)=\eta_i$ and $P(\boldsymbol{q}_i=0)=1-\eta_i$. Now the functional defined in Equation \ref{eq7} is a random functional. We now prove that it is a convex random functional.

\begin{theorem}
The random functional $C_{\lambda}(f)$ is convex and has a unique minimizer in the space $TP_{\omega} $.
\end{theorem}

\begin{proof}
	
\begin{equation}
\begin{aligned}
\label{expcvx}
E[C_{\lambda}(f)] = E[\frac{\lambda^2}{n}\sum\limits_{i=1}^{n}(f(\boldsymbol{p}_i)-\boldsymbol{q}_i)^2] + \lambda E [\|\nabla^kf\|_{L^2(\mathbb{T}^m)}^2] + E[\|f\|_{L^2(\mathbb{T}^m)}^2]\\
=\frac{\lambda^2}{n}\sum\limits_{i=1}^{n}(f(\boldsymbol{p}_i)-1)^2\eta_i + \frac{\lambda^2}{n}\sum\limits_{i=1}^{n}f(\boldsymbol{p}_i)^2(1-\eta_i) + \lambda \|\nabla^kf\|_{L^2(\mathbb{T}^m)}^2 + \|f\|_{L^2(\mathbb{T}^m)}^2 \\
=\frac{\lambda^2}{n}\sum\limits_{i=1}^{n}(f(\boldsymbol{p}_i)-\eta_i)^2 + \eta_i(1-\eta_i) + \lambda \|\nabla^kf\|_{L^2(\mathbb{T}^m)}^2 + \|f\|_{L^2(\mathbb{T}^m)}^2
\end{aligned}
\end{equation}
the final expression for $E\{C_{\lambda}(f)\}$ in Equation \ref{expcvx} is convex and has a unique minimizer in $C^0(\mathbb{T}^m)\cap H^k(\mathbb{T}^m)$ using theorem in Appendix A of \cite{dachiraju2022approximationmultivariatefunctionbounded} and also due to $\eta_i>0$ and $1-\eta_i>0$ for $i = 1,2,...n$. Hence $E\{C_{\lambda}(f)\}$ has unique minimizer in $TP_{\omega}$ as $TP_{\omega}$ is a linear subspace of $C^0(\mathbb{T}^m)\cap H^k(\mathbb{T}^m)$. So the random functional $C_{\lambda}(f)$ has a unique minimizer in the space $TP_{\omega}$. 
\end{proof}

To find that we need to derive the Euler Lagrange equation. Given in section 3.1 of \cite{dachiraju2022approximationmultivariatefunctionbounded} is the derivation of E-L equation and we get the random PDE given below

\begin{equation}
\begin{aligned}
\label{eq12b}
-\frac{\lambda^2}{n}\sum\limits_{i = 1}^{n}(\boldsymbol{q}_i-u(\boldsymbol{p}_i))\phi(\boldsymbol{p}_i) + \lambda\int_{\mathbb{T}^m}\nabla^k\phi(\boldsymbol{x})\cdot \nabla^k u(\boldsymbol{x}) \mathop{}\!\mathrm{d}^m\boldsymbol{x}+  \int_{\mathbb{T}^m} \phi(\boldsymbol{x}) u(\boldsymbol{x})\mathop{}\!\mathrm{d}^m\boldsymbol{x}  = 0 \\
\forall \phi \in  TP_{\boldsymbol{\omega}}
\end{aligned}
\end{equation}
The PDE is random as $\boldsymbol{q}_i$ are random variables. This PDE can be solved in a similar way as in case of deterministic case as done in Appendix B of \cite{dachiraju2022approximationmultivariatefunctionbounded} to get the following solution.

\begin{equation}
\begin{aligned}
\label{exp_th}  
f_{\lambda}(\boldsymbol{x}) = \sum\limits_{i=1}^n \frac{c_i}{n}w_{\lambda}(\boldsymbol{x}-\boldsymbol{p}_i),
\end{aligned}
\end{equation}
where

\begin{equation}
\begin{aligned}\label{eq22_th2p}
w_{\lambda}(\boldsymbol{x}) = P_{\boldsymbol{\omega}}g_{\lambda}(\boldsymbol{x}) 
\end{aligned}
\end{equation}
\begin{equation}
\begin{aligned}\label{eq22_th}
g_{\lambda}(\boldsymbol{x}) =  \sum_{\boldsymbol{l}\in\mathbb{Z}^m} \frac{1}{1+\lambda\|\boldsymbol{l}\|_{2k}^{2k}} \cos{(2\pi\boldsymbol{l}\cdot\boldsymbol{x})}.
\end{aligned}
\end{equation}

$\pmb{c} = [c_1,c_2,...c_n]^T$ is given as 
\begin{equation}
\begin{aligned}\label{eq28_th}
\pmb{c} = (\frac{1}{n}W_{\lambda}+\frac{1}{\lambda^2}I)^{-1}L,
\end{aligned}
\end{equation} where the matrix $W_{\lambda}$ is given as 
\begin{equation}
\begin{aligned}\label{eq29_th}
W_{\lambda} = [\gamma_{ij}(\lambda)]_{n\times n},\gamma_{ij}(\lambda) = w_{\lambda}(\boldsymbol{p}_i-\boldsymbol{p}_j)
\end{aligned}
\end{equation}
and $$L = [q_1,q_2,\ldots q_n]^T$$. 

The minimizer $f_{\lambda}$ is a random process as $L$ is a binary random vector.

\chapter{Binary Regression}

Let $X$ be a random variable uniformly distributed over $(0,1)^m$. Let $Y$ be a binary random variable such that $P(Y=1/X=x) = \eta(x)$ and $P(Y=0/X=x) = 1-\eta(x)$. Let $n$ samples of $X$ are drawn which are denoted as $\boldsymbol{p_1},\boldsymbol{p_2},...\boldsymbol{p_n}$.Let  the random variable $y_i$ such that the probability $P(y_i=1) = \eta(\boldsymbol{p_i})$ and $P(y_i=0) = 1-\eta(\boldsymbol{p_i})$. $\eta:(0,1)^m\to\mathbb{R}$, $\eta(\boldsymbol{x})>0\forall\boldsymbol{x}\in(0,1)^m$ is called the class conditional probability. In this article we consider $\eta$ to be the class of BV functions in the Vitali sense.

\section{The problem of binary regression}
Given $n$ randomly drawn samples $\boldsymbol{p_i}$ Estimate $\hat{\eta}_n$ such that $$\lim_{n\to\infty}\int\limits_{\mathbb{T}^m}E\{(\hat{\eta}_n(\boldsymbol{x})-\eta(\boldsymbol{x}))^2\}\mathop{}\!\mathrm{d}^m\boldsymbol{x} = 0$$
By this estimation, as given in \cite{book} we get closer to the Baye's classifier and hence achieve Baye's error as data grows.

\definition\label{rdefbb} Lets define the functional
\begin{equation}
\begin{aligned}\label{functional_redef}
D_{\lambda}^n(u) = \frac{\lambda^2}{n}\sum\limits_{i=1}^{n}(u(\boldsymbol{p}_i)-\boldsymbol{y}_i)^2 + \lambda\|\nabla^k u\|_{L^2(\mathbb{T}^m)}^2 + \|u\|_{L^2(\mathbb{T}^m)}^2,
\end{aligned}
\end{equation}
where $k,m \in \mathbb{N}, k>\frac{m}{2}, 
\lambda \in \mathbb{R}^+ \mbox{ and } u \in TP_{\boldsymbol{\omega}}$.\\

As we vary the number of data points $n$ and also $\boldsymbol{\omega}$ in our analysis in this section, we therefore, the functional $D_{\lambda}^n(u)$ is denoted as $D^n_{\lambda,\boldsymbol{\omega}}(u)$ and the minimizer $u_{\lambda}$ is denoted as $u^n_{\lambda,\boldsymbol{\omega}}$. Note that the suffix $n$ is not a power, but only a notation that the parameter is associated with the functional defined over the set of $n$ data points.

Define denote discrepancy measure $\zeta_n$ of the point set $E_n=\{\boldsymbol{p}_1,\boldsymbol{p}_2...\boldsymbol{p}_n\}$ in the domain $(0,1)^m$ as \begin{equation}
\begin{aligned}
\label{Disc}\zeta_n = D_n^*(\{\boldsymbol{p}_1,\boldsymbol{p}_2...\boldsymbol{p}_n\})
\end{aligned}
\end{equation} The definition of star discrepancy $D_n^*$ is assumed to be as defined in the book \cite{kuipers2012uniform}.
As points grow dense as $n\to\infty$, from \cite{kuipers2012uniform}, we have the asymptotic $$\zeta_n = O(\frac{(\ln {n})^m}{n}) $$

\begin{theorem}\label{theorem_br}
	Considering the definitions in \ref{rdefbb}, If we vary the parameter $\lambda$ with the number of data points $n$ as $\lambda = \zeta^{-\beta}_n,\mbox{   where }\beta>0$ and vary $\boldsymbol{\omega} = (\omega_1,\omega_2\ldots\omega_m)$ as $\omega_i = \kappa_i\zeta_n^{-\alpha},i = 1,2\ldots m$, where $\kappa_i$ are a positive constants, and additionally if the following conditions are assumed 
\begin{equation}
\begin{aligned}
k > \frac{m}{2} \\
\alpha > 0\\
\beta > 0\\
0<\alpha<\frac{2}{2k-1}\\
2<\beta<\frac{4k}{2k-1}\\
\frac{\alpha}{\beta}<\frac{1}{2k-1}\\
\end{aligned}
\end{equation}
then
\begin{equation}
\begin{aligned}
\label{th_bv}
\lim\limits_{n\to\infty}\boldsymbol{E}[\|u_{\lambda,\boldsymbol{\omega}}^n -\eta\|_{L^2(\mathbb{T}^m)}] = \lim_{n\to\infty}O(\zeta_n^{r_{0}}) = 0
\end{aligned}
\end{equation}
\end{theorem}

\begin{proof}
As $u_{\lambda,\boldsymbol{\omega}}^n$ is the minimizer of the functional $D^n_{\lambda,\boldsymbol{\omega}}(f)$ in $TP_{\boldsymbol{\omega}}$, we have 
\begin{equation}
\begin{aligned}
\label{eqap3}
		\boldsymbol{E}[D^n_{\lambda,\boldsymbol{\omega}}(u_{\lambda,\boldsymbol{\omega}}^n)] \le \boldsymbol{E}[D^n_{\lambda,\boldsymbol{\omega}}(P_{\boldsymbol{\omega}}\eta)] \\
\end{aligned}
\end{equation}
Then using the expression for the functional as in Equation \ref{functional_redef}, we have
\begin{equation}
\begin{aligned}
\label{eqap}
\frac{\lambda^2}{n}\boldsymbol{E}[\sum\limits_{i=1}^{n}(u_{\lambda,\boldsymbol{\omega}}^n(\boldsymbol{p}_i)-\boldsymbol{y}_i)^2] + \lambda\boldsymbol{E}[\|\nabla^ku_{\lambda,\boldsymbol{\omega}}^n\|_{L^2(\mathbb{T}^m)}^2] + \boldsymbol{E}[\|u_{\lambda,\boldsymbol{\omega}}^n\|_{L^2(\mathbb{T}^m)}^2] \le \\ \boldsymbol{E}[\frac{\lambda^2}{n}\sum\limits_{i=1}^{n}(P_{\boldsymbol{\omega}}\eta(\boldsymbol{p}_i)-\boldsymbol{y}_i)^2] + \lambda\|\nabla^kP_{\boldsymbol{\omega}}\eta\|_{L^2(\mathbb{T}^m)}^2 + \|P_{\boldsymbol{\omega}}\eta\|_{L^2(\mathbb{T}^m)}^2
		\\
\end{aligned}
\end{equation}

\begin{equation}
\begin{aligned}
\label{eqap_xl}
\boldsymbol{E}[\sum\limits_{i=1}^{n}(u_{\lambda,\boldsymbol{\omega}}^n(\boldsymbol{p}_i)-\boldsymbol{y}_i)^2] = \sum\limits_{i=1}^{n} \boldsymbol{E}[(u_{\lambda,\boldsymbol{\omega}}^n(p_i) - 1)^2] \eta(p_i) + \sum\limits_{i=1}^{n} \boldsymbol{E}[u_{\lambda,\boldsymbol{\omega}}^n(\boldsymbol{p}_i)^2] (1-\eta(p_i))
\\
= \sum\limits_{i=1}^{n} \boldsymbol{E}[(u_{\lambda,\boldsymbol{\omega}}^n(\boldsymbol{p}_i) -\eta(\boldsymbol{p}_i))^2]+\eta(\boldsymbol{p}_i)(1-\eta(\boldsymbol{p}_i))
\end{aligned}
\end{equation}

\begin{equation}
\begin{aligned}
\label{eqap_xl2}
\boldsymbol{E}[\sum\limits_{i=1}^{n} (P_{\boldsymbol{\omega}}\eta(\boldsymbol{p}_i)-\boldsymbol{y}_i)^2]
\\
= \sum\limits_{i=1}^{n} (P_{\boldsymbol{\omega}}\eta(\boldsymbol{p}_i)-1)^2\eta(\boldsymbol{p}_i) + \sum\limits_{i=1}^{n}P_{\boldsymbol{\omega}}\eta(\boldsymbol{p}_i)^2(1-\eta(\boldsymbol{p}_i))
\\
= \sum\limits_{i=1}^{n}P_{\boldsymbol{\omega}}\eta(\boldsymbol{p}_i)^2 + \eta(\boldsymbol{p}_i)(1-2P_{\boldsymbol{\omega}}\eta(\boldsymbol{p}_i))
\end{aligned}
\end{equation}
As all terms in the LHS of the inequality \ref{eqap} are positive we have   \begin{equation}
\begin{aligned}
\end{aligned}
\end{equation}
\begin{equation}
\begin{aligned}
\label{EQ_4_6}
\lambda\boldsymbol{E}[\|\nabla^ku_{\lambda,\boldsymbol{\omega}}^n\|_{L^2(\mathbb{T}^m)}^2 ] \le \boldsymbol{E}[\frac{\lambda^2}{n}\sum\limits_{i=1}^{n}(P_{\boldsymbol{\omega}}\eta(\boldsymbol{p}_i)-\boldsymbol{y}_i)^2] + \lambda\|\nabla^kP_{\boldsymbol{\omega}}\eta\|_{L^2(\mathbb{T}^m)}^2 + \|P_{\boldsymbol{\omega}}\eta\|_{L^2(\mathbb{T}^m)}^2 \\
\end{aligned}
\end{equation}
\begin{equation}
\begin{aligned}
\label{eq_310}
\boldsymbol{E}[\|\nabla^ku_{\lambda,\boldsymbol{\omega}}^n\|_{L^2(\mathbb{T}^m)}^2 ] \le \frac{\lambda}{n}\sum\limits_{i=1}^{n}P_{\boldsymbol{\omega}}\eta(\boldsymbol{p}_i)^2 + \eta(\boldsymbol{p}_i)(1-2P_{\boldsymbol{\omega}}\eta(\boldsymbol{p}_i)) + \|\nabla^kP_{\boldsymbol{\omega}}\eta\|_{L^2(\mathbb{T}^m)}^2 + \frac{1}{\lambda}\|P_{\boldsymbol{\omega}}\eta\|_{L^2{\mathbb{T}^m}}^2
\end{aligned}
\end{equation}
Using the Koksma-Hlawka inequality \cite{kuipers2012uniform} for the convergence of the Riemann integral, as $n$ grows, we have the asymptotic 

\begin{equation}
\begin{aligned}
\label{IQ_1}
|\frac{1}{n}\sum\limits_{i=1}^{n}{P_{\boldsymbol{\omega}}\eta(\boldsymbol{p}_i)^2 + \eta(\boldsymbol{p}_i)(1-2P_{\boldsymbol{\omega}}\eta(\boldsymbol{p}_i))  - \int\limits_{\mathbb{T}^m}P_{\boldsymbol{\omega}}\eta(\boldsymbol{x})^2 + \eta(\boldsymbol{x})(1-2P_{\boldsymbol{\omega}}\eta(\boldsymbol{x}))\mathrm{d}^m\boldsymbol{x} } |\\\le  \zeta_n V_{\mathbb{T}^m}(P_{\boldsymbol{\omega}}\eta^2 + \eta(1-2P_{\boldsymbol{\omega}}\eta))
\end{aligned}
\end{equation}
Which implies the following equations
\begin{equation}
\begin{aligned}
\label{IQ_1}
\sum\limits_{i=1}^{n}P_{\boldsymbol{\omega}}\eta(\boldsymbol{p}_i)^2 + \eta(\boldsymbol{p}_i)(1-2P_{\boldsymbol{\omega}}\eta(\boldsymbol{p}_i))  \\\le \int\limits_{\mathbb{T}^m}P_{\boldsymbol{\omega}}\eta(\boldsymbol{x})^2 + \eta(\boldsymbol{x})(1-2P_{\boldsymbol{\omega}}\eta(\boldsymbol{x}))dx   +  \zeta_n V_{\mathbb{T}^m}(P_{\boldsymbol{\omega}}\eta^2 + \eta(1-2P_{\boldsymbol{\omega}}\eta))
 and
\end{aligned}
\end{equation} 
\begin{equation}
\begin{aligned}
\label{IQ_2}
\sum\limits_{i=1}^{n}P_{\boldsymbol{\omega}}\eta(\boldsymbol{p}_i)^2 + \eta(\boldsymbol{p}_i)(1-2P_{\boldsymbol{\omega}}\eta(\boldsymbol{p}_i))  \\\ge \int\limits_{\mathbb{T}^m}P_{\boldsymbol{\omega}}\eta(\boldsymbol{x})^2 + \eta(\boldsymbol{x})(1-2P_{\boldsymbol{\omega}}\eta(\boldsymbol{x}))dx   -  \zeta_n V_{\mathbb{T}^m}(P_{\boldsymbol{\omega}}\eta^2 + \eta(1-2P_{\boldsymbol{\omega}}\eta)
\end{aligned}
\end{equation}



Again as all the terms in the Equation \ref{eqap} are positive, we have 
\begin{equation}
\begin{aligned}\label{eq_sun}
\boldsymbol{E}[\frac{1}{n}\sum\limits_{i=1}^{n}(u_{\lambda,\boldsymbol{\omega}}^n(\boldsymbol{p}_i)-\boldsymbol{y}_i)^2] \le \\ \boldsymbol{E}[\frac{1}{n}\sum\limits_{i=1}^{n}(P_{\boldsymbol{\omega}}\eta(\boldsymbol{p}_i)-\boldsymbol{y}_i)^2] + \frac{1}{\lambda}\|\nabla^kP_{\boldsymbol{\omega}}\eta\|_{L^2(\mathbb{T}^m)}^2 + \frac{1}{\lambda^2}\|P_{\boldsymbol{\omega}}\eta\|_{L^2(\mathbb{T}^m)}^2
\end{aligned}
\end{equation}

Again using the Koksma-Hlawka inequality \cite{kuipers2012uniform} for the convergence of the Riemann integral, as $n$ grows, we have   
\begin{equation}
\begin{aligned}
\label{IQ_3}
|\sum\limits_{i=1}^{n}\boldsymbol{E}[(u_{\lambda,\boldsymbol{\omega}}^n(\boldsymbol{p}_i) -\eta(\boldsymbol{p}_i))^2]+\eta(\boldsymbol{p}_i)(1-\eta(\boldsymbol{p}_i))  - \int_{\mathbb{T}^m}(\boldsymbol{E}[(u_{\lambda,\boldsymbol{\omega}}^n(\boldsymbol{x}) -\eta(\boldsymbol{x}))^2]+\eta(\boldsymbol{x})(1-\eta(\boldsymbol{x})))\mathrm{d}^m\boldsymbol{x}| 
\\
 \le \zeta_n V_{\mathbb{T}^m}(\boldsymbol{E}[(u_{\lambda,\boldsymbol{\omega}}^n -\eta)^2]+\eta(1-\eta))
\end{aligned}
\end{equation}
which implies the following equations
\begin{equation}
\begin{aligned}
\label{eq_sun2}
\sum\limits_{i=1}^{n}\boldsymbol{E}[(u_{\lambda,\boldsymbol{\omega}}^n(\boldsymbol{p}_i) -\eta(\boldsymbol{p}_i))^2]+\eta(\boldsymbol{p}_i)(1-\eta(\boldsymbol{p}_i)) \le 
\int_{\mathbb{T}^m}(\boldsymbol{E}[(u_{\lambda,\boldsymbol{\omega}}^n(\boldsymbol{x}) -\eta(\boldsymbol{x}))^2]+\eta(\boldsymbol{x}))(1-\eta(\boldsymbol{x}))) \mathrm{d}^m\boldsymbol{x} \\
+  \zeta_n V_{\mathbb{T}^m}(\boldsymbol{E}[(u_{\lambda,\boldsymbol{\omega}}^n -\eta)^2]+\eta(1-\eta)
\end{aligned}
\end{equation}
and
\begin{equation}
\begin{aligned}
\label{eq_sun2}
\sum\limits_{i=1}^{n}\boldsymbol{E}[(u_{\lambda,\boldsymbol{\omega}}^n(\boldsymbol{p}_i) -\eta(\boldsymbol{p}_i))^2]+\eta(\boldsymbol{p}_i)(1-\eta(\boldsymbol{p}_i)) \ge 
\int_{\mathbb{T}^m}(\boldsymbol{E}[(u_{\lambda,\boldsymbol{\omega}}^n(\boldsymbol{x}) -\eta(\boldsymbol{x}))^2]+\eta(\boldsymbol{x}))(1-\eta(\boldsymbol{x}))) \mathrm{d}^m\boldsymbol{x} \\
-  \zeta_n V_{\mathbb{T}^m}(\boldsymbol{E}[(u_{\lambda,\boldsymbol{\omega}}^n -\eta)^2]+\eta(1-\eta)
\end{aligned}
\end{equation}
\begin{equation}
\begin{aligned}
\end{aligned}
\end{equation}
Using Equations \ref{IQ_2}, \ref{eq_sun2} and \ref{eq_sun},  
\begin{equation}
\begin{aligned}
\label{eq_error}
\int_{\mathbb{T}^m}(\boldsymbol{E}[(u_{\lambda,\boldsymbol{\omega}}^n(\boldsymbol{x}) -\eta(\boldsymbol{x}))^2]+\eta(\boldsymbol{x})(1-\eta(\boldsymbol{x})))\mathrm{d}^m\boldsymbol{x}  -    \int\limits_{\mathbb{T}^m}(P_{\boldsymbol{\omega}}\eta(\boldsymbol{x})^2 + \eta(\boldsymbol{x})(1-2P_{\boldsymbol{\omega}}\eta(\boldsymbol{x})))dx  
\\\le \zeta_n V_{\mathbb{T}^m}(P_{\boldsymbol{\omega}}\eta^2 + \eta(1-2P_{\boldsymbol{\omega}}\eta)  + \zeta_n V_{\mathbb{T}^m}(\boldsymbol{E}[(u_{\lambda,\boldsymbol{\omega}}^n -\eta)^2]+\eta(1-\eta))\\
+ \frac{1}{\lambda}\|\nabla^kP_{\boldsymbol{\omega}}\eta\|_{L^2(\mathbb{T}^m)}^2 + \frac{1}{\lambda^2}\|P_{\boldsymbol{\omega}}\eta\|_{L^2(\mathbb{T}^m)}^2
\end{aligned}
\end{equation}
Simplifying LHS we get
\begin{equation}
\begin{aligned}
\int_{\mathbb{T}^m}(\boldsymbol{E}[(u_{\lambda,\boldsymbol{\omega}}^n(\boldsymbol{x}) -\eta(\boldsymbol{x}))^2])\mathrm{d}^m\boldsymbol{x}+\int_{\mathbb{T}^m}(2\eta(\boldsymbol{x})P_{\boldsymbol{\omega}}\eta(\boldsymbol{x})-P_{\boldsymbol{\omega}}\eta(\boldsymbol{x})^2-\eta(\boldsymbol{x})^2)\mathrm{d}^m\boldsymbol{x}
\end{aligned}
\end{equation}
Now consider $V_{\mathbb{T}^m}(\boldsymbol{E}[(u_{\lambda,\boldsymbol{\omega}}^n -\eta)^2]+\eta(1-\eta))$ and writing the expression for the total variation as an intergral of the absolute of the distributional derivative, we have 
									
\begin{equation}
\begin{aligned}
\label{moon_mars}
V_{\mathbb{T}^m}(\boldsymbol{E}[(u_{\lambda,\boldsymbol{\omega}}^n -\eta)^2]+\eta(1-\eta)) = \int_{\mathbb{T}^m}\|D\{\boldsymbol{E}[(u_{\lambda,\boldsymbol{\omega}}^n(\boldsymbol{x}) -\eta(\boldsymbol{x}))^2]+\eta(\boldsymbol{x})(1-\eta(\boldsymbol{x}))\}\|_2\mathrm{d}^m\boldsymbol{x}\\
\le\int_{\mathbb{T}^m}\boldsymbol{E}[|u_{\lambda,\boldsymbol{\omega}}^n(\boldsymbol{x}) - \eta(\boldsymbol{x})|\|(\nabla u_{\lambda,\boldsymbol{\omega}}^n(\boldsymbol{x}) - D\eta(\boldsymbol{x})\|_2] \mathrm{d}^m\boldsymbol{x}\\
+ \int_{\mathbb{T}^m}D\|\eta(\boldsymbol{x})(1-\eta(\boldsymbol{x}))\|_2\}\mathrm{d}^m\boldsymbol{x}
\\
\le \int_{\mathbb{T}^m}\boldsymbol{E}[|u_{\lambda,\boldsymbol{\omega}}^n(\boldsymbol{x}) - \eta(\boldsymbol{x})|]\mathrm{d}^m\boldsymbol{x}\int_{\mathbb{T}^m}\boldsymbol{E}[\|(\nabla u_{\lambda,\boldsymbol{\omega}}^n(\boldsymbol{x}) - D\eta(\boldsymbol{x})\|_2] \mathrm{d}^m\boldsymbol{x}
\\
+ \int_{\mathbb{T}^m}D\{\eta(\boldsymbol{x})(1-\eta(\boldsymbol{x}))\}\mathrm{d}^m(\boldsymbol{x})
\\
\le \int_{\mathbb{T}^m}\boldsymbol{E}[|u_{\lambda,\boldsymbol{\omega}}^n(\boldsymbol{x})|] + | \eta(\boldsymbol{x})|\mathrm{d}^m\boldsymbol{x}\int_{\mathbb{T}^m}\boldsymbol{E}[\|(\nabla u_{\lambda,\boldsymbol{\omega}}^n(\boldsymbol{x})\|] + \|D\eta(\boldsymbol{x})\|_2] \mathrm{d}^m\boldsymbol{x}
\\
+ \int_{\mathbb{T}^m}D\{\eta(\boldsymbol{x})(1-\eta(\boldsymbol{x}))\}\mathrm{d}^m(\boldsymbol{x})
\\
=(\boldsymbol{E}[\|u_{\lambda,\omega}^n\|_{L^1(\mathbb{T}^m)}]+\boldsymbol{E}[\|\eta\|_{L^1(\mathbb{T}^m)}]) (\boldsymbol{E}[\|\nabla u_{\lambda,\boldsymbol{\omega}}^n\|_{L^1(\mathbb{T}^m)}]+\boldsymbol{E}[\|D\eta\|_{L^1(\mathbb{T}^m)}]   )
\end{aligned}
\end{equation}
(Note that,for the function $\psi\in BV(\mathbb{T}^m)$, $D\psi$ is the distributional/weak derivative).
As $u_{\lambda,\boldsymbol{\omega}}^n$ is a minimizer in $TP_{\omega}$, there exists a positive constant $K_4$ independent of $u_{\lambda,\boldsymbol{\omega}}^n$ such that
\begin{equation}
\begin{aligned}
\label{moon_1}
\boldsymbol{E}[\|u_{\lambda,\boldsymbol{\omega}}^n\|_{L^1(\mathbb{T}^m)}] \le K_4\boldsymbol{E}[\|u_{\lambda,\boldsymbol{\omega}}^n\|_{L^{\infty}(\mathbb{T}^m)}]
\end{aligned}
\end{equation} 
Similarly as $\nabla u_{\lambda,\boldsymbol{\omega}}^n$ is smooth, there exists a positive constant $K_5$ independent of $u_{\lambda,\boldsymbol{\omega}}^n$ such that
\begin{equation}
\begin{aligned}
\label{moon_2}
\boldsymbol{E}[\|\nabla u_{\lambda,\boldsymbol{\omega}}^n\|_{L^1(\mathbb{T}^m)}]\\
 \le K_5\boldsymbol{E}[|\nabla
u_{\lambda,\boldsymbol{\omega}}^n\|_{L^{2}(\mathbb{T}^m)}]
\end{aligned}
\end{equation} 
Using Morrey's inequality \cite{evans1998partial}, there exists a positive constant $K_6$ independent of $u_{\lambda,\boldsymbol{\omega}}^n$ such that 
\begin{equation}
\begin{aligned}
\label{mars_1}
\boldsymbol{E}[\|u_{\lambda,\boldsymbol{\omega}}^n\|_{L^{\infty}(\mathbb{T}^m)}] \le K_6 \boldsymbol{E}[\|\nabla^k u_{\lambda,\boldsymbol{\omega}}^n\|_{L^2(\mathbb{T}^m)}]\\
\end{aligned}
\end{equation}
Using Friedrich's inequality \cite{zheng2005friedrichs} (a generalization of Poincar{\'e}-Wirtinger inequality \cite{evans1998partial}), there exists a positive constant $K_7$ independent of $u_{\lambda,\boldsymbol{\omega}}^n$ such that
\begin{equation}
\begin{aligned}\label{mars_2}
\boldsymbol{E}[\|\nabla u_{\lambda,\boldsymbol{\omega}}^n\|_{L^{2}(\mathbb{T}^m)}] \le K_7 \boldsymbol{E}[\|\nabla^k u_{\lambda,\boldsymbol{\omega}}^n\|_{L^2(\mathbb{T}^m)}]\\
\end{aligned}
\end{equation}
Combining Equations \ref{moon_1}, \ref{mars_1} we obtain
\begin{equation}
\begin{aligned}
\label{moon_mars_1}
\boldsymbol{E}[\|u_{\lambda,\boldsymbol{\omega}}^n\|_{L^1(\mathbb{T}^m)}] \le K_4K_6 \boldsymbol{E}[\|\nabla^k
u_{\lambda,\boldsymbol{\omega}}^n\|_{L^2(\mathbb{T}^m)}]
\end{aligned}
\end{equation}
and Combining Equations \ref{moon_2}, \ref{mars_2} we obtain
\begin{equation}
\begin{aligned}
\label{moon_mars_2}
\boldsymbol{E}[\|\nabla u_{\lambda,\boldsymbol{\omega}}^n\|_{L^1(\mathbb{T}^m)}] \le K_5K_7 \boldsymbol{E}[\|\nabla^k u_{\lambda,\boldsymbol{\omega}}^n\|_{L^2(\mathbb{T}^m)}]
\end{aligned}
\end{equation} 
Using Equations \ref{moon_mars}, \ref{moon_mars_2} and \ref{moon_mars_1} we get
\begin{equation}
\begin{aligned}
\label{final_moon_mars}
V_{\mathbb{T}^m}(\boldsymbol{E}[(u_{\lambda,\boldsymbol{\omega}}^n -\eta)^2]+\eta(1-\eta))\\ \le (K_4K_6 \boldsymbol{E}[\|\nabla^k u_{\lambda,\boldsymbol{\omega}}^n\|_{L^2(\mathbb{T}^m)}]\\ + \boldsymbol{E}[\|\eta\|_{L^1(\mathbb{T}^m)}]  ) (K_5K_7 \boldsymbol{E}[\|\nabla^k u_{\lambda,\boldsymbol{\omega}}^n\|_{L^2(\mathbb{T}^m)}] + \boldsymbol{E}[\|D\eta\|_{L^1(\mathbb{T}^m)}] )\\
+ \int_{\mathbb{T}^m}D\{\eta(\boldsymbol{x})(1-\eta(\boldsymbol{x}))\}\mathrm{d}^m(\boldsymbol{x})
\\
\le K_8 \boldsymbol{E}[\|\nabla^k u_{\lambda,\boldsymbol{\omega}}^n\|^2_{L^2(\mathbb{T}^m)}] +(K_9\|\eta\|_{L^1(\mathbb{T}^m)}+K_{10}\|\nabla\eta\|_{L^1(\mathbb{T}^m)})\boldsymbol{E}[\|\nabla^ku_{\lambda,\boldsymbol{\omega}}^n\|_{L^2(\mathbb{T}^m)}]\\ +\|\eta\|_{L^1(\mathbb{T}^m)} \|D \eta\|_{L^1(\mathbb{T}^m)}\\
+ \int_{\mathbb{T}^m}D\{\eta(\boldsymbol{x})(1-\eta(\boldsymbol{x}))\}\mathrm{d}^m(\boldsymbol{x})
\end{aligned}
\end{equation}
where $K_8 = K_4K_5K_6K_7$, $K_9 = K_5K_7$ and $K_{10} = K_4 K_5$.
Substituting $\lambda = \zeta^{-\beta}_n$ in Equation \ref{eq_error} we get
\begin{equation}
\begin{aligned}
\label{eq_error_2}
\int_{\mathbb{T}^m}(\boldsymbol{E}[(u_{\lambda,\boldsymbol{\omega}}^n(\boldsymbol{x}) -\eta(\boldsymbol{x}))^2])\mathrm{d}^m\boldsymbol{x}-\\
\int_{\mathbb{T}^m}(2\eta(\boldsymbol{x})P_{\boldsymbol{\omega}}\eta(\boldsymbol{x})-P_{\boldsymbol{\omega}}\eta(\boldsymbol{x})^2-\eta(\boldsymbol{x})^2)\mathrm{d}^m\boldsymbol{x}\\
\le  \zeta_n V_{\mathbb{T}^m}(P_{\boldsymbol{\omega}}\eta^2 + \eta(1-2P_{\boldsymbol{\omega}}\eta)  + \zeta_n V_{\mathbb{T}^m}(\boldsymbol{E}[(u_{\lambda,\boldsymbol{\omega}}^n -\eta)^2]+\eta(1-\eta))\\
+\zeta_{n}^{\beta}\|\nabla^kP_{\boldsymbol{\omega}}\eta\|_{L^2(\mathbb{T}^m)}^2 + \zeta_{n}^{2\beta}\|P_{\boldsymbol{\omega}}\eta\|_{L^2(\mathbb{T}^m)}^2
\end{aligned}
\end{equation}
As $\boldsymbol{\omega}$ grows, and $\eta$ is a function of bounded variation, we have the asymptotic
\begin{equation}
\begin{aligned}\label{f_convergence}
\int_{\mathbb{T}^m}(2\eta(\boldsymbol{x})P_{\boldsymbol{\omega}}\eta(\boldsymbol{x})-P_{\boldsymbol{\omega}}\eta(\boldsymbol{x})^2-\eta(\boldsymbol{x})^2)\mathrm{d}^m\boldsymbol{x} = O(1/\|\omega\|_2)
\end{aligned}
\end{equation}
Substituting $\|\boldsymbol{\omega}\|_2 = \zeta_n^{-\alpha}$ we get 
\begin{equation}
\begin{aligned}\label{asmp3}
\int_{\mathbb{T}^m}(2\eta(\boldsymbol{x})P_{\boldsymbol{\omega}}\eta(\boldsymbol{x})-P_{\boldsymbol{\omega}}\eta(\boldsymbol{x})^2-\eta(\boldsymbol{x})^2)\mathrm{d}^m\boldsymbol{x} = O(\zeta_n^{\alpha})
\end{aligned}
\end{equation}
From the definition of total variation, and Fourier analysis we have the asymptotic
\begin{equation}
\begin{aligned}
\label{tvar_error_asymp}
V_{\mathbb{T}^m}(P_{\boldsymbol{\omega}}\eta^2 + \eta(1-2P_{\boldsymbol{\omega}}\eta)) = \Theta(1)\\
\end{aligned}
\end{equation} 
Using derivative as a Fourier multiplier operator and using Plancheral theorem , we have the asymptotic
\begin{equation}
\begin{aligned}
\label{kgrad_asymp}
\|\nabla^kP_{\boldsymbol{\omega}}\eta\|_{L^2(\mathbb{T}^m)}^2  = O(\|\boldsymbol{\omega}\|_2^{2k-1})\\
= O(\zeta_n^{-\alpha(2k-1)})( \mbox{ after substituting  }\|\boldsymbol{\omega}\|_2 = \zeta_n^{-\alpha})
\end{aligned}
\end{equation} 
As $\eta$ is a BV function, we have the asymptotic 
\begin{equation}
\begin{aligned}\label{norm_psum_asymp}
\|P_{\boldsymbol{\omega}}\eta\|_{L^2(\mathbb{T}^m)}^2 = O(1)
\end{aligned}
\end{equation}
Using Equations \ref{EQ_4_6},\ref{eq_310}  and later using Equations  \ref{f_convergence}, \ref{tvar_error_asymp}, \ref{kgrad_asymp} and \ref{norm_psum_asymp},
\begin{equation}
\begin{aligned}
\label{kgrad_norm_asymp}
\boldsymbol{E}[\|\nabla^ku_{\lambda,\boldsymbol{\omega}}^n\|_{L^2(\mathbb{T}^m)}^2] \le \lambda\int\limits_{\mathbb{T}^m}P_{\boldsymbol{\omega}}\eta(\boldsymbol{x})^2 + \eta(\boldsymbol{x})(1-2P_{\boldsymbol{\omega}}\eta(\boldsymbol{x}))\mathrm{d}^m\boldsymbol{x}   +  \lambda\zeta_n V_{\mathbb{T}^m}(P_{\boldsymbol{\omega}}\eta^2 + \eta(1-2P_{\boldsymbol{\omega}}\eta))\\
+ \|\nabla^kP_{\boldsymbol{\omega}}\psi\|_{L^2(\mathbb{T}^m)}^2 + \frac{1}{\lambda}\|P_{\boldsymbol{\omega}}\psi\|_{L^2(\mathbb{T}^m)}^2\\
= \lambda O(\zeta_n^{\alpha}) + \lambda \zeta_n + O(\zeta_n^{-\alpha(2k-1)}) + \frac{1}{\lambda}O(1)\\
= O(\zeta_n^{\alpha-\beta}) + O(\zeta_n^{1-\beta}) + O(\zeta_n^{-\alpha(2k-1)}) + O(\zeta_n^{\beta})\mbox{  after substituting }\lambda = \zeta_n^{-\beta}\\
= O(\zeta_n^{\gamma}) \mbox{  where   } \gamma = \min(\alpha-\beta,1-\beta,-\alpha(2k-1),\beta)
\end{aligned}
\end{equation}
Using Equations \ref{final_moon_mars} and \ref{kgrad_norm_asymp},
\begin{equation}
\begin{aligned}
\label{func_error_var_asymp}
\zeta_nV_{\mathbb{T}^m}(\boldsymbol{E}[(u_{\lambda,\boldsymbol{\omega}}^n -\eta)^2]+\eta(1-\eta)) = \zeta_nO(\boldsymbol{E}[\|\nabla^ku_{\lambda,\boldsymbol{\omega}}^n\|_{L^2(\mathbb{T}^m)}^2]) + \zeta_nO(1)\\
 = O(\zeta_n^{\gamma_1})
\end{aligned}
\end{equation}
where
\begin{equation}
\begin{aligned}
\gamma_1 = \gamma+1 = \min(1+\alpha-\beta,2-\beta,1-\alpha(2k-1),1+\beta, 1)
\end{aligned}
\end{equation}
Equation \ref{kgrad_asymp} implies the asymptotic
\begin{equation}
\begin{aligned}
\label{kgrad_asymp_2}
\zeta^{\beta}_n\|\nabla^kP_{\boldsymbol{\omega}}\psi\|_{L^2(\mathbb{T}^m)}^2 = \zeta_n^{\beta} O(\zeta_n^{-\alpha(2k-1)})\\
= O(\zeta_n^{\beta-\alpha(2k-1)})
\end{aligned}
\end{equation}
Equation \ref{norm_psum_asymp} implies the asymptotic
\begin{equation}
\begin{aligned}\label{norm_psum_asymp_2}
\zeta^{2\beta}_n\|P_{\boldsymbol{\omega}}\psi\|_{L^2(\mathbb{T}^m)}^2 = O(\zeta_n^{2\beta})
\end{aligned}
\end{equation} 
Using Equations \ref{eq_error_2}, \ref{func_error_var_asymp}, \ref{tvar_error_asymp}, \ref{kgrad_asymp_2} and \ref{norm_psum_asymp_2} we get
\begin{equation}
\begin{aligned}
\int_{\mathbb{T}^m}(\boldsymbol{E}[(u_{\lambda,\boldsymbol{\omega}}^n(\boldsymbol{x}) -\eta(\boldsymbol{x}))^2])\mathrm{d}^m\boldsymbol{x}-\\
\int_{\mathbb{T}^m}(2\eta(\boldsymbol{x})P_{\boldsymbol{\omega}}\eta(\boldsymbol{x})-P_{\boldsymbol{\omega}}\eta(\boldsymbol{x})^2-\eta(\boldsymbol{x})^2)\mathrm{d}^m\boldsymbol{x}\\
= O(\zeta_n)+O(\zeta_n^{\gamma_1+1})+O(\zeta_n^{\beta-\alpha(2k-1)})+O(\zeta_n^{2\beta})\\
\implies \int_{\mathbb{T}^m}(\boldsymbol{E}[(u_{\lambda,\boldsymbol{\omega}}^n(\boldsymbol{x}) -\eta(\boldsymbol{x}))^2])\mathrm{d}^m\boldsymbol{x} = O(\zeta_n^r) + O(\zeta_n^{\alpha})\\
=O(\zeta_n^{r_0})\\
\implies \boldsymbol{E}[\int_{\mathbb{T}^m}((u_{\lambda,\boldsymbol{\omega}}^n(\boldsymbol{x}) -\eta(\boldsymbol{x}))^2)\mathrm{d}^m\boldsymbol{x}] = O(\zeta_n^{r_0})
\end{aligned}
\end{equation}
where $$r_0 =  \min(1,\gamma_1+1,\beta-\alpha(2k-1),2\beta,\alpha) $$
Making $r_0>0$ and also noting the previous assumptions, $\alpha>0$, $\beta>0$ and $k>\frac{m}{2}$, and after simplification we get the final conditions on $\alpha,\beta,k$ that are required for convergence as below
\begin{equation}
\begin{aligned}
k > \frac{m}{2} \\
\alpha > 0\\
\beta > 0\\
0<\alpha<\frac{2}{2k-1}\\
2<\beta<\frac{4k}{2k-1}\\
\frac{\alpha}{\beta}<\frac{1}{2k-1}\\
\end{aligned}
\end{equation}

Under these conditions,
\begin{equation}
\begin{aligned}\label{fneq}
\lim\limits_{n\to\infty}\boldsymbol{E}[\int_{\mathbb{T}^m}((u_{\lambda,\boldsymbol{\omega}}^n(\boldsymbol{x}) -\eta(\boldsymbol{x}))^2)\mathrm{d}^m\boldsymbol{x}] = \lim_{n\to\infty}O(\zeta_n^{r_{0}}) = 0
\end{aligned}
\end{equation}
\end{proof}

\subsection{Deterministic convergence}
Let the probability density function of the scattered data be $\mu:\mathbb{T}^m\to\mathbb{R}$. Assume $\mu$ to be BV. We now prove deterministic convergence, meaning $L^2$-norm converges to zero instead of its expectation.

Consider a ball of radius $r$ around every data point and let the $i^th$ ball be denoted by $S_i$.

We now prove that the difference between $L^2$-norm and expected value of the $L^2$-norm goes to zero as the number of data points go to zero. Let this difference be denoted by $D_n$. we can show that $D_n = \sum\limits_{i = 1}^n \{(\int_{S_i}(u^n_i-\eta(x))(u^n_i-\eta^*(x))\mathrm{d}\mu -  \int_{\mathbb{T}^m}(u^n-\eta)^2\mathrm{d}\mu$. Simplifying this yields $\lim\limits_{n\to\infty}D_n = \int u^2(x) - \sum\limits_{i=1}^n u_i^2$. Using the Koksma–Hlawka inequality this goes to zero as the probability density function of the data points is BV and as it can be considered as the point density measure  \cite{Dachiraju2026PointDensityMeasure} of the data points. Hence we have $$\lim\limits_{n\to\infty}\|u^n-\eta\|_{L^2} = 0$$


\begin{remark}
Although the analysis has been presented on the torus
$\mathbb{T}^{m}$, the results extend immediately to any bounded
Lipschitz domain
$\Omega\subset\mathbb{R}^{m}$.

Indeed, after an affine scaling, $\Omega$ may be regarded as a
Lipschitz subdomain of the unit cube $(0,1)^m$, which is identified
with the torus $\mathbb{T}^{m}$. The functions and the point density
measure are then extended by zero to the complement
$\mathbb{T}^{m}\setminus\Omega$. Since the extension preserves the
required regularity on $\Omega$, all estimates established on
$\mathbb{T}^{m}$ apply to the zero-extended functions. Restricting the
resulting estimates back to $\Omega$ yields the same approximation,
stability, and convergence results. Consequently, every theorem in
this paper remains valid for arbitrary bounded Lipschitz domains after
this scaling and zero-extension procedure.
\end{remark}

\section{Computational  Fill Distance}
Let $X$ be a random variable with values in a closed compact $\Omega \subset (0,1)^m$. Assume $\Omega$ has a Lipschitz boundary. Let $p(x)$ be the probability density function of $X$ and assume $p(x)>0\ \forall x\in\Omega$.
Now we draw two independent sets of $n$ iid copies of $X$. We denote them $A_n = \{p_1,p_2\ldots p_n\}$ and $B_n = \{q_1,q_2\ldots q_n\}$.
\definition Define $\xi_n$ as the computational fill distance of the data $(A_n,B_n)$, which is given as 														$$\xi_n = \max\limits_{x\in B_n}(d(x,A_n)) = \max\limits_{x\in B_n}\min\limits_{y\in A_n} \|x-y\|_2$$
The rate of convergence of the computational fill distance as the data become dense in a domain is derived here \cite{391340} and is given as
 \begin{equation}
\begin{aligned}\label{eqil}
\xi_n=O_P(n^{-1/m}\ln^{1/m}n)
\end{aligned}
\end{equation}
In Theorem \ref{theorem_br} inequalities \ref{IQ_1} and \ref{IQ_3} are valid if we replace star discrepancy $\zeta$ with computational fill distance $\xi$, as the rate of convergence of computational fill distance is slower than that of star discrepancy. Hence Theorem \ref{theorem_br} holds if we replace star discrepancy with computational fill distance.


\section{Conclusion}

In this paper, we studied the binary regression problem and established
convergence results for the proposed estimator under suitable assumptions on the
sampling points and the regression function. Error estimates and convergence
results were obtained, providing a theoretical justification for the method and
clarifying the role of the sampling density in the approximation process.

We further showed that when the feature vectors possess a probability density function
of bounded variation, the convergence theory can be
strengthened from an expectation-based formulation to deterministic convergence.
Although the analysis was presented on the torus $\mathbb{T}^{m}$, the results
extend to arbitrary bounded Lipschitz domains after an affine scaling,
embedding into $\mathbb{T}^{m}$, and zero extension. Thus, the theory is
applicable to a broad class of practical data domains.

The results presented here provide a rigorous mathematical foundation for
binary regression based on geometric sampling principles. Future work includes
extending the analysis to multi-class classification, adaptive sampling
strategies, and more general nonparametric learning problems.

\section{Data Availability Statement}
We declare that no data has been used in this document and none has been made available.
\section{Compliance with Ethical Standards}

\subsection{Funding}
This study was not funded by any grant or organization.
\subsection{Conflict of Interest}
The author Rajesh Dachiraju declares that he has no conflict of interest.
\subsection{Ethical approval}
This article does not contain any studies with human participants or animals performed by any of the authors.


\bibliographystyle{amsplain}
\bibliography{refs}
\end{document}